\documentclass[11pt,a4paper]{article}

\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\DeclareFontFamily{OMX}{cmex}{}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\definecolor{ink}{HTML}{133D54}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newcommand{\Z}{\mathbf Z}\newcommand{\Q}{\mathbf Q}\newcommand{\F}{\mathbf F}
\newcommand{\I}{\mathcal J}\newcommand{\OO}{\mathcal O}
\newcommand{\nr}{\operatorname{Nrd}}\newcommand{\SK}{\operatorname{SK}_1}
\newcommand{\Fr}{\operatorname{Frac}}\newcommand{\res}{\operatorname{res}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\art}{\mathcal D}\newcommand{\logg}{\mathcal L}
\newcommand{\Dq}{\Q_p/\Z_p}\newcommand{\Ccl}{\mathcal C}
\newcommand{\Gal}{\operatorname{Gal}}
\title{The Simultaneous Reduced-Norm and Relative-Boundary Kernel for Equivariant Iwasawa Determinants}
\author{Requirebuzz}
\date{}
\begin{document}
\maketitle\thispagestyle{plain}
\begin{abstract}
For specified torsion-free virtually abelian pro-\(p\) groups \(G=L\rtimes T\), we compute the entire simultaneous kernel of reduced norm and relative boundary over every finite unramified extension of \(\mathbf Q_p\), including at \(p=2\). When \(L\) is a faithful sum of permutation lattices and inflated norm lattices for quotients \(Q_i\) of common exponent \(e\), the kernel is \(\bigoplus_i \mathbf Z/(|Q_i|/e)\). An integral logarithm argument using conjugacy-class measures and actual commutators gives exhaustion. We also describe the distinct integral Artin determinant kernel, its finite-layer behavior, restriction of lattice classes to arbitrary open subgroups, and a finiteness bound for general faithful lattices. Every finite abelian \(p\)-group is realized in a Galois extension containing the cyclotomic direction. A dyadic realization over a totally real base is for a specified central block and permits complex places upstairs. Neither existence of zeta elements nor exhaustion over ramified coefficient fields is asserted.
\end{abstract}

\section{The exact kernel}
For a finite extension $K/\Q_p$ with integer ring $\OO$ put $\Lambda=\OO[[G]]$. Write $D=D_K(G)$ for the classical quotient algebra and use right modules. Our invariant from \cite[Part II]{E} is
\[
 J_K(G)=\ker\!\left(K_1(D)\xrightarrow{(\nr,\partial)}
 Z(D)^\times\times K_0(\Lambda,D)\right)
 =\SK(D)\cap\im K_1(\Lambda).
\]
Here the second description uses relative exactness. Equivalently the relative class of an automorphism is zero exactly when its class comes from the order. A nonempty fibre of the pair is a torsor for $J_K(G)$. Write $\art_K(G)$ for the kernel on $K_1(\Lambda)$ of the determinants at all continuous finite-image representations over $\overline{\Q}_p$, using one fixed embedding of $K$. Its generic image is contained in $J_K(G)$ by restriction to the open lattice below (first replace $V$ by its action image and enlarge $T_0$ accordingly). The two kernels have different domains.

Let $T$ be a finite rank free abelian pro-$p$ group mapping onto a finite abelian $p$-group $V$ with kernel $T_0$. A $V$-lattice is a finite free $\Z_p$-module with $V$-action. Set
\[
 G=L\rtimes T,\qquad A=L\times T_0,\qquad
 \I_Q=\Z_p[Q]/\Z_p N_Q,\quad N_Q=\sum_{x\in Q}x .
\]
Use additive notation for lattices, $V$ and $K_1$-classes. The brackets $[x]$ denote the class of a group element. A permutation lattice has a basis permuted by $V$.

\newpage
\begin{thm}[Exhaustion and exact realization]\label{main}
Suppose $V$ is noncyclic of exponent $e$, $K/\Q_p$ is unramified and $L$ is faithful of the form
\[
 L=P\oplus\bigoplus_{i=1}^s\operatorname{Inf}_{Q_i}^{V}\I_{Q_i},
 \qquad Q_i=V/N_i,\quad \exp Q_i=e,
\]
where $P$ is a permutation lattice, possibly zero. Put $n_i=|Q_i|$ and let $u_i$ be the image of the identity basis element. Then
\[
 \boxed{\quad \bigoplus_i\Z/(n_i/e)\xrightarrow{\ \sim\ }J_K(G),
 \qquad (a_i)\longmapsto \sum_i a_i[u_i].\quad}
\]
The integral kernel $\art_K(G)$ is zero even for ramified $K$. The displayed classes retain their orders and independence after arbitrary finite coefficient extensions. Exhaustion is asserted only over unramified coefficients.
\end{thm}

In particular this settles the complementary-summand question of \cite[Theorem 1.1]{W} for these coefficients and noncyclic $V$. When $p=2$, $V=C_2^2$, $T=\Z_2^2$ and $L=\I_V$, the entire group is $C_2$. The nonidentity class cannot have a lift with all Artin determinants one. We do not compute the absolute $\SK(D)$.

\begin{cor}\label{prescribe}
For any positive $m_1,\ldots,m_s$, put $a=\max m_i$ and take $V=C_{p^a}^2$, $T=\Z_p^2$ and $Q_i=C_{p^a}\times C_{p^{m_i}}$ by reducing the second coordinate. Take $P=0$. Then $G$ is torsion-free, metabelian, topologically generated by $s+2$ elements, of dimension $2+\sum_i(p^{a+m_i}-1)$, and
\[
 J_K(G)\simeq\bigoplus_i\Z/p^{m_i}
\]
for every finite unramified $K/\Q_p$.
\end{cor}
\begin{proof}
Some $Q_i=V$, so the action is faithful. The two acting generators and the $u_i$ generate by translation. The lattice extension is torsion-free since both $L$ and $T$ are. Apply Theorem~\ref{main}.
\end{proof}
The zero group is obtained with $L=\Z_p[V]$. The construction uses inflation. Induction of smaller norm lattices in \cite[Theorem 1.2]{W} has different cyclic restrictions. We treat its transfer and integral Artin kernel separately.

\paragraph{Placement and inputs.}
This paper continues Parts II--III of \cite{E}. Part II gives a finite-action annihilator, while Part III computes prime-to-$p$ data. The main upper bound here is independent of the Tate-group computation in \cite[\S4]{W}. For transparency we give the short lower test from \cite[\S\S2--3]{W} in full. We use no arithmetic existence statement and require no compatibility over larger Galois groups. The finite integral logarithm, the integral determinant kernel and continuity are specified below before use. Theorem~\ref{finitebound} supplies a bound even for lattices with no global supply of cocycles. Section~\ref{arithmetic} alone uses a freeness theorem for Galois groups.

\section{A field calculation and a lower test}
Assume $L$ faithful. Put $M_A=\Fr\OO[[A]]$, $F_A=M_A^V$. The quotient algebra is the crossed product $\bigoplus_{v\in V}M_A t_v$ for lifts $t_v\in T$ with $t_0=1$. Indeed lattice denominators divide products of their translates. Left multiplication on the right $M_A$-space splits this algebra: $M_A\otimes_{F_A}M_A$ supplies the diagonal projectors by the fixed-field theorem and the lifts permute the lines transitively. The dimension is $|V|^2$ over $F_A$, so the centre is $F_A$ and the determinant is reduced norm. Regular elements become invertible by finite dimensionality. On $A$ the norm is the group product of the $V$-translates. For an integral unit the determinant is the determinant of the same lattice matrix over $\OO[[A]]$. Evaluating it on all finite characters of $A$ gives the Artin determinants of induced representations. Characters separate the finite group algebras after inverting $p$, proving the inclusion concerning $\art_K(G)$ above.

We use the following elementary cyclic calculation repeatedly. If $\sigma$ is a field automorphism of order $d$ and $\prod_{i=0}^{d-1}\sigma^i(w)=1$, then $w=\sigma(f)/f$ for some $f\ne0$. Apply the operator
$\sum_{i=0}^{d-1}(\prod_{h<i}\sigma^h(w))^{-1}\sigma^i$
to a suitable field element. This operator is nonzero by independence of automorphisms (a shortest linear relation shortens upon multiplying the argument by a separating element and subtracting a multiple). When $\sigma$ is induced by conjugation this is a single commutator.

\begin{lem}[Character test, after the preceding draft]\label{detect}
For any faithful $V$-lattice, any finite extension of $\Q_p$ as coefficient field and $x\in L$ with $N_Vx=0$, suppose $[x]=0$ in $K_1(D)$. Every $V$-invariant finite $p$-power character $\eta$ of $L$ satisfies $\eta(x)^e=1$, with $e=\exp V$.
\end{lem}
\begin{proof}
If $V=1$ use commutativity. Otherwise enlarge coefficients to contain the values of $\eta$ and $\mu_e$. Lattice denominators stay nonzero. Twist $x\mapsto\eta(x)x$ on $L$ and fix $T$, an automorphism since the values are one in the residue field and $\eta$ is invariant. Let $E_0=\Fr\OO[[T_0]]$ and $E=\Fr\OO[[T]]$ in the enlarged coefficients. The lifts $t_v$ form an $E_0$-basis of $E$ by the free coset decomposition followed by localization. In particular $E$ is a field.

Embed the twisted lattice ring in $E_0[[X_1,\ldots,X_d]]$ via basis elements of $L$ sent, before twisting, to $1+X_i$. Formal logarithms over $E_0$ linearize the action. Simultaneous diagonalization gives eigenvariables $z_i$. Take least lexicographic exponents and initial coefficients, extending to fractions by quotients. For $\sum m_v t_v$ take the least exponent among its coefficients, collecting its initial coefficients on the $t_v$ into an element of $E^\times$. With $\tau_\beta(t_v)=(v(z^\beta)/z^\beta)t_v$ the initial products are
\[
 (z^\alpha c)(z^\beta d)=z^{\alpha+\beta}\tau_\beta(c)d.
\]
Thus $D$ is a domain and hence a division ring, also before enlargement. The initial coefficient is multiplicative modulo the subgroup of $E^\times$ generated by $\tau(f)/f$ for all character twists $\tau$ of $T/T_0$. It kills commutators and therefore factors through $K_1$ by \cite[III.1.2.4]{Weibel}. Its value on the lattice element is $\eta(x)$.

At the prime of a uniformizer in $\OO[[T]]$ each twist is the identity modulo $\zeta_e-1$ and fixes the uniformizer. Factoring out its power shows the same congruence to one for every ratio. A $p$-power root congruent to one to this depth has order dividing $e$, by $v_p(\zeta_{p^j}-1)=1/\varphi(p^j)$.
\end{proof}

For copy $i$ of Theorem~\ref{main}, $N_Vu_i=0$ and the coinvariants are $\Z/n_i$ by augmentation. Choose a cyclic subgroup of order $e$ mapping isomorphically to one of order $e$ in $Q_i$. Summing translates of $u_i$ over representatives in $Q_i$ modulo that subgroup gives a vector of cyclic norm zero, of class $(n_i/e)[u_i]$. The cyclic calculation kills it. Conversely an invariant character sending $u_i$ to a primitive $n_i$-th root, trivial elsewhere, gives the required lower bound in any linear relation by Lemma~\ref{detect}. This proves the injection and its persistence. The issue is surjectivity.

\section{What all Artin determinants fix}\label{integral}
For a $V$-module $X$ write $B^j(X)$ for the kernel of restriction in $H^j(V,X)$ to all subgroups generated by at most two elements. We call them bicyclic. Put $M=\Hom_{\Z_p}(L,\Z_p)$ with contragredient action. Write $(-)^\vee$ for continuous dual into $\Dq$.

\begin{thm}[Artin tests on one tower]\label{artin}
For every prime, every finite $K/\Q_p$ and any $V$-lattice $L$, without faithfulness,
\[
 \art_K(L\rtimes T)^\vee\simeq B^2(M).
\]
At $(L/p^rL)\rtimes T_r$ with $T_r$ any finite abelian $p$-group mapping onto $V$, the answer is $B^1(M/p^rM)$. The identifications are compatible with inflation on duals. In particular for the infinite group $G$ one has $\art_K(G)=0$ if $V$ is bicyclic, or if $L$ is a sum of permutation lattices and lattices $\operatorname{Ind}_H^V\operatorname{Inf}_Q^H\I_Q$ for subgroups $H$ and quotients $Q$ of $H$.
\end{thm}

\paragraph{Inputs.}
For a finite $p$-group $P_0$ use \cite[(1.2), Theorems 1.6, 1.7 and 3.28]{CPT2} first with $R=\Z_p$. This complete normal DVR satisfies the standing hypotheses: Frobenius is the identity, its coinvariants are torsion-free, $(p)$ is prime and the indicated unramified integer rings are local with trivial commutative determinant kernel. The only $p$-regular element is $1$. Thus the finite Artin kernel is naturally
\[
 H_2(P_0,\Z)\Big/\sum_{C\le P_0,\ C\ {\rm abelian}}\im H_2(C,\Z).
\]
Use the transfer isomorphism to $\Z_p$ for the maximal unramified subextension and the inclusion isomorphism from there to $\OO$ for the totally ramified part, by \cite[(2.1) and Theorem 2.23]{IV}, where the kernel is defined using split determinants. Both commute with group quotients, as is seen on matrices using a coefficient basis. The rings here are adic by \cite[Proposition 3.2]{WitA}, since our groups have finitely generated open pro-$p$ subgroups. Continuity \cite[Proposition 3.5]{WitC} applies to them and to finite group rings. The cofinal ideals given by coefficient reduction and finite group quotients give
$K_1(\OO[[G]])=\varprojlim_U K_1(\OO[G/U])$.
All finite determinants factor through such quotients.

\begin{proof}[Proof of Theorem~\ref{artin}]
Dualizing the finite formula identifies the dual with central extension classes by $\Dq$ splitting on abelian subgroups. Indeed divisibility makes the coefficient injective, so dualizing bar chains computes cohomology. Splitting on abelian groups means that lifts of any commuting pair commute, since an abelian extension by a divisible group splits. In the limit we use continuous cocycles. Each factors through a finite quotient by compactness. If it preserves commuting pairs on $G$, the set of pairs on which the two orders of the cocycle give different values is compact and its commutators avoid $1$. Some open normal subgroup avoids that compact image. At a sufficiently fine quotient the cocycle thus preserves commuting pairs already. The same factorization applies to coboundaries. This proves the continuous description, since the dual of an inverse limit of finite groups is the direct limit of their duals (images at any fixed level eventually stabilize).

Write $X=L$ or $L/p^rL$, and $S=T$ or $T_r$. Split such an extension on $X$ and $S$ separately, using a finite quotient as above. The central cross term $a_t(y)$ in the product of $(x,t)$ and $(y,s)$ is additive in $y$ and satisfies
\[
 a_{t+s}(y)=a_s(y)+a_t(sy).
\]
It vanishes for $t\in\ker(S\to V)$ by commutativity. Changing splittings changes it by $b((t-1)y)$ up to sign. It gives a class in $H^1(V,X^\vee)$, using $t\mapsto a_{-t}$ for the left action. Conversely the displayed law constructs the extension using this term as two-cocycle.

For each pair $t,s$ the condition is exactly
\[
 (t-1)y-(s-1)x=0\quad\Longrightarrow\quad a_t(y)-a_s(x)=0.
\]
The right-hand functional therefore factors through the image of the left-hand map and extends to $X$. For lattices the image is closed, and the extension is continuous by elementary divisors and divisibility. Thus a single $b$ works on both generators, equivalently on their subgroup. The converse follows by substitution. Every pair in $V$ lifts to $S$. We obtain the stated kernel in degree one with coefficients $X^\vee$. For lattices use $0\to M\to M\otimes\Q_p\to X^\vee\to0$ and rational averaging in positive degrees. For finite layers use $m(x)/p^r$ modulo $\Z_p$.

A locally trivial cocycle vanishes on any kernel acting trivially, and so descends to the faithful quotient. For $X=\I_Q$, its dual lattice is the augmentation ideal $I_Q$ of $\Z_p[Q]$. The augmentation sequence gives $H^2(Q,I_Q)=H^1(Q,\Z_p)=0$ since regular coefficients are acyclic. This proves vanishing after descent for the discrete dual. For induced summands evaluate a cocycle on $H$ at the identity coset. If the evaluation is a coboundary then so is the original cocycle. Indeed write coinduced functions as $f(hx)=hf(x)$ with action by right translation of the argument. After subtracting a coboundary to make the evaluation zero on $H$, the function $b(x)=a(x)(1)$ for a left cocycle $a$ satisfies $b(hx)=hb(x)$ and $a(g)(x)=b(xg)-b(x)$. Finite-index induction and coinduction agree by coset decomposition. For a trivial lattice on $H$ use local triviality on every cyclic subgroup. This covers permutation summands.
\end{proof}

In \cite[Theorem 12.1 and Lemma 12.4]{O} the ambient group is the absolute Galois group of a number field, and one may enlarge the finite quotient outside the chosen tower. Here the obstruction is internal to the prescribed group. For earlier finite bicyclic vanishing by Barge see \cite[final remark of Section 4]{Kang}. We use the argument above.

\section{Eliminating the logarithm}\label{logsection}
Assume through Section~\ref{conclude} that $K/\Q_p$ is finite unramified, $V$ noncyclic and $L$ faithful. Write $F$ for coefficient Frobenius and $\Tr=\Tr_{K/\Q_p}$. Denote the profinite space of conjugacy classes by $\Ccl(G)$. Put
\[
 \mathcal M=\OO[[\Ccl(G)]],\qquad \Phi(a\langle g\rangle)=F(a)\langle g^p\rangle .
\]
Here $\langle g\rangle$ in a measure denotes a point mass. Measures on clopens form the inverse limit of the free class modules of finite quotients, since classes not conjugate are separated at some finite level by compactness. Let $\varepsilon$ be total mass and
$\omega(a\langle g\rangle)=\Tr(a)\bar g$ in $G^\ab=L_V\oplus T$, extended continuously.

\begin{lem}[Integral logarithm]\label{loglemma}
For an integral unit $u$, at each finite group level put
\[
 \logg(u)=(1-\Phi/p)\ell(u),\qquad
 \ell(u)=\text{class projection of }\log u .
\]
Take the scalar augmentation separately, with zero logarithm on roots of unity. These expressions for $\logg$ give a homomorphism into $\mathcal M$, with $\omega\logg=0$ and
$\varepsilon\logg(u)=(1-F/p)\log\varepsilon(u)$.
Every element of $\ker\varepsilon\cap\ker\omega$ occurs from an augmentation-one unit. If $\logg(u)=0$, its integral $K_1$-class is the product of a scalar root, a group element and an element of $\art_K(G)$.
\end{lem}
\begin{proof}
At finite $p$-group level apply \cite[(3.2), Theorems 3.4, 3.15, 3.17, Proposition 3.18]{CPT1} and \cite[(1.3)]{CPT2} on the augmentation ideal. The coefficients are a complete torsion-free domain with Frobenius lift. Also $(p)$ is prime, tensoring with unramified integers gives a finite product of local rings and $\OO/(1-F)\OO=\Z_p$ by trace. For the last equality use residue-field trace, whose kernel is the image of $1-F$ by dimension, and lift successively modulo powers of $p$. The cotangent map of \cite[Proposition 3.18]{CPT1} gives precisely $\omega$. Scalar logarithms lie in $p\OO$, including at two, so their extra term is integral and supported at $1$. The augmentation-one logarithm converges at finite level because the augmentation ideal modulo $p$ is nilpotent.

Finite surjectivity passes to the limit by compactness of the augmentation-one units: any finite collection of requirements is solved at a common finer quotient whose augmentation-one units lift. The group rings are local by residue-field augmentation and the nilpotence just noted. The class projection of the logarithm is determined by the finite determinants by character traces, so the resulting homomorphism factors through integral $K_1$. For the kernel statement the scalar logarithm vanishes since $p-F$ is invertible on $\OO$. Its argument is a root of unity by injectivity on sufficiently deep principal units. At each finite level the remaining determinant is that of a group element. Compactness of $G$ chooses a single element for all levels.
\end{proof}

For $0\le j\le a$ with $e=p^a$ let $\mathcal M_j$ be the part over elements of $V$ of order $p^j$. Use a subscript for each component. In particular $\mathcal M_0$ is supported on $A$ modulo the action. Define
\[
 R(b)=\sum_{j=0}^a p^{-j}\Phi^j b_j\ \in\ \mathcal M_0[1/p].
\]
If $\nr(u)=1$ then $R(\logg(u))=0$. Indeed use finite quotients by open normal subgroups contained in $A$. The lattice determinant is one. Taking the logarithm of the determinant gives the trace of the logarithm (first take a power close to one). Left multiplication in the coset basis has zero trace off $A$ and trace the sum of translates on $A$. Pushing back to the class module gives $|V|\ell(u)_0=0$ over $K$. Since $\Phi$ lowers each positive index by one, the terms telescope to $(1-\Phi/p)\ell(u)_0$. Only the integral logarithm needs to be a bounded measure.

\begin{lem}[Power fibres]\label{power}
Let $Z$ be a finite set of cocycles $z:V\to L$ whose values at each $v$ represent all classes in
\[
 \ker(N_{\langle v\rangle}:L\to L)/(v-1)L .
\]
Put $\theta_z(x,t)=(x+z(\bar t),t)$. If $R(b)=0$, then
\[
 b=(p-\Phi)B+\sum_{z\in Z}(\theta_z-1)b_z,\qquad
 B\in\bigoplus_{j>0}\mathcal M_j,\quad b_z\in\ker\varepsilon .
\]
\end{lem}
\begin{proof}
At the highest remaining index $j>0$, multiplication by $p^j$ gives $\Phi^j b_j=0$ modulo $p$. Two points with conjugate $p^j$-th powers have the same $T$ coordinate because $T$ has no torsion. After conjugating one, their difference in $L$ is killed by $N_{\langle v\rangle}$, where $v$ is the common action. Changing the first coordinate by $(v-1)L$ is conjugation by a lattice element. Thus the fibres on conjugacy classes are exactly the orbits generated by the twists. Each twist fixes $A$ pointwise.

Modulo $p$ the kernel of this pushforward is the sum of the twist differences. Indeed Frobenius on coefficients is invertible. The sum is closed by compactness and finiteness of $Z$. Continuous linear forms over the residue field on the measure space are locally constant test functions, by the inverse limit description. Those annihilating the differences factor continuously through the compact image and extend therefrom by clopen separation. They therefore annihilate the kernel of pushforward. Such forms separate a point from a closed subspace by a finite quotient. Lifting gives $b_j=pB_j+\sum_z(\theta_z-1)b_{z,j}$. Measures lift by compactness on finite clopen partitions. Subtract the differences and $(p-\Phi)B_j$. Both have $R=0$ and the highest index drops. At index zero $R$ is the identity. Subtract from each $b_z$ its mass times $\langle1\rangle$ without changing the result.
\end{proof}

\begin{lem}[Exponentials off the lattice]\label{expo}
If $B$ is supported on the positive indices and $p\varepsilon B$ is the logarithm of a scalar unit, then $(p-\Phi)B$ is the integral logarithm of a unit trivial in $K_1(D)$.
\end{lem}
\begin{proof}
A measure supported at a fixed $v\ne0$ in $V$ lifts to an element $X$ of the corresponding homogeneous piece of $\Lambda$ by compactness, as for finite class modules. We will use the following observation. A character $\chi$ of a subgroup $S\le V$ with values in the coefficient field is afforded by a nonzero element $f$ of the lattice field with $s(f)/f=\chi(s)$ for $s\in S$. Apply the character projector to a suitable field element, using independence of automorphisms. Conjugation by $f^{-1}$ therefore multiplies a homogeneous term by its character value. The same rule applies to convergent series by grouping the finitely many homogeneous pieces.

For odd $p$ take each $v$ separately and use $\exp(pX)$. After adjoining $\zeta_p$, use a character on $\langle v\rangle$ taking $v$ to $\zeta_p$. The elements $X$ and $\exp(p\zeta_p^i X)$ commute since their series are limits of polynomials in $X$. In the division ring they generate a commutative field over the centre. Conjugation above acts with order $p$ on this field if $X\ne0$ and the product of the conjugates of $\exp(pX)$ is one. The cyclic calculation of Section 2 kills its class. Restriction of scalars back multiplies the original class by the extension degree dividing $p-1$: the lattice denominators give the scalar-extended algebra, as coefficient norms clear all new denominators. Also the class is killed by $|V|$. In fact its reduced norm is one by extension, and extension to the splitting field $M_A$ followed by restriction multiplies the class by $|V|$. This proves triviality over the original field. The integral logarithm is $(p-\Phi)$ on the class projection of $X$.

At two, join two vertices of $V\setminus\{0\}$ if a character of the subgroup they generate sends both to $-1$. This graph is connected: connect any vertex to an involution outside its cyclic subgroup and use that any two distinct involutions are joined. Such an outside involution exists by noncyclicity. We can decompose $B$ into measures, each supported on one vertex or an edge, with each mass $a'$ satisfying $2a'=\log c$ for some $c\in\OO^\times$. Indeed first subtract each component's mass times a point mass above its vertex. Move the remaining point masses to one fixed vertex along paths by writing differences of point masses. Each difference has mass zero and the final mass satisfies the assumption.

For a lift $X$ of any one of these pieces take
\[
 y=c\exp\big(2(X-a')\big).
\]
The exponential converges in the profinite ring: $(X-a')^k$ tends to zero modulo each finite coefficient and group quotient by augmentation nilpotence, and $2^k/k!$ is integral. At every finite group level it converges $2$-adically with the usual logarithm identity, since a power of the augmentation ideal lies in $2$ times the ring. Equivalently use the series in the topologically nilpotent variable $X-a'$ with coefficients of $\exp(2Z)-1$ in $2\Z_2$. Hence $\ell(y)$ is the class projection of $2X$. Conjugation sends $X$ to $-X$ and fixes scalars. The product of the two conjugates is $c^2\exp(-4a')=1$, using injectivity of log on $1+4\OO$ and $c\equiv1\bmod 2$ (remove a Teichm\"uller root first). The exponentials multiply by the formal identity in the two commuting topologically nilpotent variables $X-a'$ and $-X-a'$. On the commutative field generated by $X$ and the two conjugates over the centre the action has order two if $X\ne0$. Thus $y$ is a commutator. A zero lift may simply be omitted. Taking the finite product proves the claim.
\end{proof}

\begin{lem}[Cocycle differences]\label{twist}
Let $\mathcal T$ be the subgroup of $\mathcal M$ generated by $(\theta_z-1)b$ for cocycles $z$ and $b\in\ker\varepsilon$. Modulo logarithms of units trivial in $K_1(D)$, every element of $\mathcal T$ is represented by a sum of symbols $[z,v]$ bilinear in $H^1(V,L)$ and $V$, subject to
\[
 [z,v]=0\ \text{if }z(v)\in(v-1)L,\qquad
 \omega([z,v])=z(v)\bmod I_V L .
\]
Here $I_V L=\sum_v(v-1)L$. The last equality concerns the specified representatives and the relations used in the proof.
\end{lem}
\begin{proof}
The automorphism $\theta_z$ is inner in $D$. Indeed the lattice monomials $w_v$ corresponding to $z(v)$ form a field cocycle. Choose $f=\sum_v w_v v(h)\ne0$ by independence. Then $w_v v(f)=f$ and conjugation by $f$ acts as $\theta_z$ on the crossed product. This equality holds on the completed ring since it fixes the lattice ring and has the required effect on every lift.

Work modulo the smaller subgroup generated by $(\theta_z-1)b$ with $b\in\ker\varepsilon\cap\ker\omega$. Each is $\logg(\theta_z(u)u^{-1})$ by Lemma~\ref{loglemma}, and its $\omega$ is zero. As $\theta_z$ fixes $A$, a difference on an augmentation-zero measure depends only on the projection $v$ of $\omega(b)$ to $V$: if $\omega(b)$ is represented by an element of $A$, subtract a mass difference there with the same $\omega$. Concretely fix $\lambda\in\OO$ of trace one and use $\lambda(\langle g\rangle-\langle1\rangle)$ for any chosen lift of the required element. Thus $[z,v]$ can be represented by
\[
 \lambda\big(\langle(z(v),t)\rangle-\langle(0,t)\rangle\big),\qquad \bar t=v .
\]
It is additive in $v$. The relation $\theta_{z+z'}=\theta_z\theta_{z'}$ gives additivity in $z$ since projection to $V$ is unchanged. A coboundary acts by conjugation on $G$ and the indicated local condition identifies the two point masses by conjugation in $L$. The formula for $\omega$ follows from trace one.
\end{proof}

\section{Exhaustion and its limits}\label{conclude}
We verify that the symbols in Lemma~\ref{twist} are separated by $\omega$ for the lattices of Theorem~\ref{main}. In fact this step allows arbitrary quotient exponents.

\begin{lem}\label{pairing}
For a sum of permutation and inflated norm lattices as above the cocycles required in Lemma~\ref{power} exist, and every element of $\mathcal T$ with zero $\omega$ is the logarithm of a unit trivial in $K_1(D)$.
\end{lem}
\begin{proof}
On permutation lattices $H^1$ vanishes for every subgroup by the coset argument in Section~\ref{integral} and torsion-freeness. For one copy $\I_Q$ put $n=|Q|$. The kernel acting trivially contributes no cocycles into a lattice, by finiteness. The sequence
$0\to\Z_p\xrightarrow{N_Q}\Z_p[Q]\to\I_Q\to0$
identifies $H^1(S,\I_Q)$ with $H^2(S,\Z_p)=\Hom(S,\Dq)$ for every $S\le Q$. The regular module is free on restriction, and the last equality uses rational averaging. These maps commute with restriction and characters extend by divisibility. On a cyclic group a cocycle is determined by the value on a generator, subject precisely to zero norm, modulo $(v-1)L$. This proves the first claim, including a cyclic subgroup mapping noninjectively to $Q$.

Explicitly lift $\chi(g)\in\Dq$ to $a_g\in\Q_p$ and set $f=\sum_{g\in Q}a_g g$. The coefficients of $vf-f$ are congruent to $-\chi(v)$ modulo $\Z_p$, with $v$ now denoting the image in $Q$. A cocycle representative is the image of $vf-f+a_v N_Q$ in $\I_Q$. It has coinvariant value $n\chi(v)$ in $\Z/n$, where multiplication by $n$ uses any lift. It realizes the character above since its connecting cocycle is $a_v+a_w-a_{v+w}$. In particular orthogonal pairs have zero symbol, and the second argument factors through $Q$.

For clarity, in the tensor product $\Hom(Q,\Dq)\otimes_{\Z}Q$ kill all tensors with zero evaluation. If $b_i$ are cyclic generators of orders $d_i$ with $d_1$ largest, take dual characters $\chi_i$ with value $1/d_i$. Off-diagonal terms vanish. The orthogonal pair
$(\chi_i-(d_1/d_i)\chi_1,b_i+b_1)$ for $i>1$ identifies the $i$th diagonal with $d_1/d_i$ times the first. The first has order exactly $d_1$ under evaluation. Thus the quotient injects by evaluation, also after multiplication by $n$ into $\Z/n$. Distinct summands have distinct coinvariant coordinates. Every sum with zero $\omega$ is therefore zero already modulo the smaller subgroup in the proof of Lemma~\ref{twist}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Represent an element of $J_K(G)$ by an integral unit $u$ using relative exactness and elementary row and column operations over the local ring. Its lattice determinant is one. Apply Lemma~\ref{power} to $b=\logg(u)$. Taking masses gives
\[
 (p-F)\varepsilon B=(1-F/p)\log\varepsilon(u),
 \qquad p\varepsilon B=\log\varepsilon(u).
\]
In particular the dyadic exponential correction applies even when the augmentation is not one. Since $\omega\Phi=p\omega$ and $\omega(b)=0$, the twist sum has zero $\omega$. Lemmas~\ref{expo} and \ref{pairing} remove the entire logarithm by units whose generic class is trivial. By Lemma~\ref{loglemma} and Theorem~\ref{artin} the original generic class is that of $\xi(x,t)$ with $\xi$ a scalar root and $(x,t)\in G$.

Put $n=|V|$. The lattice determinant is the sign of translation by $\bar t$ on $V$ times $\xi^n$ and the monomial with coordinates $(N_Vx,nt)$. The sign is positive, since at two the number of cycles is even by noncyclicity. Equality to one forces $t=0$, $N_Vx=0$, $\xi^n=1$. The only possible nontrivial such scalar over an unramified field is $-1$ at two. It is a commutator by the cyclic calculation for any involution of the action. Now $\ker(N_V:L_V\to L^V)$ is precisely the torsion subgroup by rational averaging. The permutation contribution is free, so the class lies in the span of the $[u_i]$. Section 2 proves the exact orders and independence. The integral assertion was proved in Section~\ref{integral}.
\end{proof}

\begin{cor}[No lattice terms]\label{nolattice}
More generally, for noncyclic $V$, faithful $L$ and unramified $K$, assume $H^1(C,L)=0$ on cyclic subgroups and $L_V$ torsion-free. Then
\[
 J_K(G)=\im\bigl(\art_K(G)\longrightarrow K_1(D)\bigr).
\]
\end{cor}
\begin{proof}
Take just the zero cocycle in Lemma~\ref{power}. The proof of Theorem~\ref{main} then leaves only the integral Artin kernel, which has trivial lattice determinant by Section 2.
\end{proof}

For example take $V$ of generator rank $d\ge3$ and $M=\ker(\Z_p[V]^d\to I_V)$, mapping the basis to $v_i-1$ for generators $v_i$. Take $L=M^*$, the integral dual. Duality gives
$0\to\I_V\to\Z_p[V]^d\to L\to0$.
The map from $(\I_V)_V$ to free coinvariants is zero, so $L_V=\Z_p^d$. On each cyclic $C$, $H^1(C,L)=H^2(C,\I_V)=H^3(C,\Z_p)=0$ by the cyclic resolution alternating the norm and generator minus one. Rationally $L$ contains $d-1$ regular copies, so it is faithful. By Section~\ref{finite} the integral Artin kernel is cyclic of order $|V|/(d_1d_2)$ for the two largest cyclic orders $d_1,d_2$. The generic image could be smaller, including zero. This example isolates the remaining localization question.

\begin{cor}[A minimal list of congruences]\label{minimal}
In Theorem~\ref{main} fix compatible roots of unity and extend the invariant character sending $u_i$ to $\zeta_{n_i}$ by one on all other summands and on $T$. Call it $\eta_i$. Let $\OO'$ contain the indicated roots and put $\delta=\zeta_e-1$. For any integral matrix class $y$ of generic norm one, write its generic image as $\sum a_i[u_i]$. Then
\[
 \det\eta_i(y)\equiv \zeta_{n_i}^{a_i}\pmod{\delta\OO'}.
\]
The residues are independent of the integral lift and recover every $a_i\bmod n_i/e$. Omitting trivial factors gives a smallest list among tests each consisting of a single finite Artin determinant reduced modulo $\delta$ and well defined on the generic classes.
\end{cor}
\begin{proof}
Use a unit representative for $y$. After twisting as in Lemma~\ref{detect} its restriction at the lattice origin is an element of $\OO'[[T]]^\times$, by the quotient homomorphism setting $L=1$. This is exactly the initial coefficient, since the constant term is a unit. Divide by the monomial representative of the generic class. The initial coefficient of the quotient is a product of twist ratios, hence one modulo $\delta$ at the uniformizer prime. For an integral series this congruence holds in $\OO'[[T]]$ itself: a denominator outside that prime cannot raise uniformizer divisibility, as the reduction is a domain. Augment $T$ to obtain the formula. The valuation test in Lemma~\ref{detect} identifies the precise modulus on $a_i$. Conversely each lift-independent test of the indicated kind is a homomorphism and takes the generators into the reduction of a cyclic group of $p$-power roots, since each generator is represented by a group element. Each test therefore has cyclic image and sees at most one dimension of $J_K(G)[p]$. This gives minimality.
\end{proof}

\section{Sharp stabilization of the finite Artin kernels}\label{finite}
Let $V$ be a finite abelian $p$-group. Write $\mathcal W$ for its
bicyclic subgroups, including all those generated by fewer than two elements. Write
\[
 |V|=p^a,\qquad \max_{W\in\mathcal W}|W|=p^c,\qquad b=a-c,
 \qquad R_r=\mathbf Z/p^r .
\]
For a $V$-module $X$ put
\[
 B^j(X)=\ker\left(H^j(V,X)\longrightarrow
        \prod_{W\in\mathcal W}H^j(W,X)\right).
\]
In positive degrees these groups are killed by $p^b$, by restriction
and corestriction for a subgroup attaining the maximum. Indeed, on
the common resolution below the composite sums $[V:W]$ copies of
the same invariant cochain.

Take $G=L\rtimes T$ as in Theorem~\ref{artin}, with $T$ an abelian
pro-$p$ lattice surjecting onto $V$. Choose compatible finite quotients
$T_r$ still mapping onto $V$, with the kernels decreasing to zero.
Set $G_r=(L/p^rL)\rtimes T_r$ for $r\ge1$ and
$M=\operatorname{Hom}_{\mathbf Z_p}(L,\mathbf Z_p)$ with contragredient action.
By Theorem~\ref{artin} the duals of the integral Artin kernels are
\[
 K_r=B^1(M/p^rM),\qquad K_\infty=B^2(M).
\]
Here the dual of the quotient map on kernels acts by inflation.
Pairing $m$ with $x$ by $m(x)/p^r$ modulo $\mathbf Z_p$ shows that
inflation $K_r\to K_{r+1}$ is induced by multiplication by $p$.
The map to $K_\infty$ is the connecting map for multiplication by
$p^r$ on $M$, by comparison with $M\subset M\otimes\mathbf Q_p$.
The finite formulas also apply with $T_r=V$ throughout.

\begin{thm}[Two summands and exact depths]\label{finite:depth}
For $r\ge\max(1,a)$ there are canonical decompositions
\[
 K_r=B^1(M)\oplus B^2(M)
\]
in which inflation is $(p,1)$ and passage to $K_\infty$ is the
second projection. If $y\in K_\infty$ has order $p^u>1$, the least
$r$ at which $y$ lies in the image of $K_r$ satisfies
\[
 u\le r\le u+c .
\]
For every nonbicyclic $V$ both bounds are attained, for every
$1\le u\le b$. In particular $a$ cannot be decreased uniformly.
\end{thm}

We first give the splitting in a more general form.
Eick--Green \cite[Theorem 2.3 and Proposition 2.4]{EG} obtain
a restriction-compatible splitting for $r\ge2a$, allowing arbitrary
primitives of the multiplied cocycle in that range.

\begin{lem}[Simultaneous splitting]\label{finite:mackey}
Let $P$ be any group of order $p^a$, $N\subset X$ modules over
$R[P]$ for a commutative ring $R$, and let multiplication by $p$
on $N$ be injective. For $j\ge1$ and $r\ge\max(1,a)$,
\[
 H^j(H,X/p^r N)\simeq H^j(H,X)\oplus H^{j+1}(H,N)
 \qquad(H\le P).
\]
The splitting is natural in the pair and compatible with restrictions,
corestrictions and conjugations, hence is a splitting of Mackey functors.
Multiplication by $p$ to the next level acts by $(p,1)$.
\end{lem}

\begin{proof}
Use the homogeneous resolution $\mathbf Z[P^{\bullet+1}]$ for every
$H$, free by the diagonal action and exact by insertion of a vertex.
On equivariant cochains of positive degree put
\[
 (s_P f)(x_0,\ldots,x_{j-1})=\sum_{t\in P}f(t,x_0,\ldots,x_{j-1}).
\]
Alternating deletion gives $ds_P+s_Pd=p^a$ in positive degrees.
The long exact sequence for $N\xrightarrow{p^r} X$ therefore gives
the required short exact sequence, with reduction on the left and
connecting map on the right. A section sends a cocycle $z$ of degree
$j+1$ with values in $N$ to $p^{r-a}s_Pz$ modulo $p^r N$.
Its differential before reduction is $p^r z$, and replacing $z$ by
$z+dh$ changes the answer by a coboundary after reduction.
The operator commutes with all translates, hence with the sums over
coset representatives defining corestriction on this common resolution.
Restriction simply forgets equivariance. The formula gives the
transition law.

The section also agrees with the formula intrinsic to $H$.
Choose an $H$-equivariant retraction $\rho:P\to H$ by choosing
representatives for $H\backslash P$ including $1$.
On tuples from $H$ the difference between $s_Pz$ and
$[P:H]s_H(z|_H)$ is the coboundary of
$\sum_{t\in P}z(t,\rho(t),-)$, by the cocycle equation.
Multiplication by $p^{r-a}$ gives the asserted agreement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{finite:depth} up to sharpness]
Apply Lemma~\ref{finite:mackey} with $X=N=M$, $P=V$, $j=1$,
and take the indicated restriction kernels.
For the depth bound choose a cocycle $z$ representing $y$ and
a cochain $h$ with $dh=p^u z$. For each $W\in\mathcal W$ write
$z|_W=dk_W$. The cocycle $h|_W-p^u k_W$ represents a class
killed by $|W|$, so $p^c h$ modulo $p^{u+c}M$ is locally a
coboundary. It maps to $y$ under the connecting map.
The opposite bound follows since $p^rK_r=0$.
\end{proof}

\subsection{Examples with all transition maps}\label{finite:examples}
Assume $b>0$. For a lattice $X$ let $\Omega X$ be the kernel of
a chosen surjection from a finite free $\mathbf Z_p[V]$-module onto $X$.
All the sequences below stay exact after reduction since their
quotients are lattices. Put
\[
 Q=\bigoplus_{W\in\mathcal W}\mathbf Z_p[V/W],
 \qquad N=\ker(Q\xrightarrow{\varepsilon}\mathbf Z_p),
\]
where each summand maps by augmentation. The following table
uses $M$ as the dual lattice, with transition induced in every row
by $x\mapsto px$ from $R_r$ to $R_{r+1}$.
\[
\begin{array}{c|c|c}
 M & K_r & K_\infty\\ \hline
 \Omega^2\mathbf Z_p & R_r[p^b] & \mathbf Z/p^b\\
 \Omega N & R_r[p^a]/R_r[p^c] & \mathbf Z/p^b\\
 N & R_r/p^bR_r & 0
\end{array}
\]

\begin{proof}[Verification and sharpness]
Write $X_r=X/p^rX$. By the ordinary connecting map,
\[
 H^1(H,(\Omega X)_r)=\widehat H^0(H,X_r)
                     = X_r^H/\operatorname{Norm}_H X_r .
\]
Indeed the free module restricts to a free module, whose invariants
are exactly its norms and whose positive cohomology vanishes.
For the latter fact, evaluate a cochain with values in the regular
module at the identity coordinate. This identifies equivariant cochains
with ordinary functions on tuples, contracted by inserting $1$.
A second shift identifies $H^1(H,(\Omega^2\mathbf Z_p)_r)$
with $\widehat H^{-1}(H,R_r)=R_r[|H|]$, the kernel of the
norm from coinvariants to invariants. Restriction from $V$ to $W$
on this last group is multiplication by $[V:W]$, the coset sum
on coinvariants. Explicitly, lift an element $t$ killed by $|V|$
to the reduced free cover of $R_r$ and take its $V$-norm. This
represents the class in $\widehat H^0(V,(\Omega\mathbf Z_p)_r)$.
The same vector is the $W$-norm of the coset sum of the lift,
which maps to $[V:W]t$. This proves the first row.

For $\Omega N$ the relevant kernel in $\widehat H^0(V,N_r)$
is exactly the kernel of the map to $\widehat H^0(V,Q_r)$.
Indeed $Q_r\to R_r$ splits over each $W$ by the fixed coset $W$.
Conversely the summand $R_r[V/W]$ has constant invariant vectors,
whose common coefficient is read modulo $|W|R_r$ in Tate degree zero.
Restriction to $W$ followed by evaluation at $W$ detects this coefficient.
The norm sequence for $0\to N_r\to Q_r\to R_r\to0$ now identifies
the desired kernel with
\[
 \operatorname{coker}\left(\widehat H^{-1}(V,Q_r)
              \longrightarrow\widehat H^{-1}(V,R_r)\right).
\]
Explicitly, a class represented by a norm from $Q_r$ is obtained
by lifting an element of $R_r[p^a]$ to $Q_r$ and taking its norm in $N_r$.
Its class is zero precisely when a lift has zero norm.
On the coinvariants of $R_r[V/W]$ the norm has kernel $R_r[|W|]$,
and augmentation on coinvariants is the identity. This gives row two.

For $M=N$, the same argument in ordinary degree one gives
$K_r=\operatorname{coker}(Q_r^V\to R_r)$.
Indeed $H^1(V,R_r[V/W])$ is detected by restriction and evaluation
at $W$. To see this directly, write a cocycle as $f(g)(xW)$.
If $f(w)(W)=0$ for $w\in W$, then $t(xW)=f(x^{-1})(W)$
is well defined and $f(g)=g t-t$ by the cocycle identity.
The augmentations of invariant vectors generate $p^bR_r$.

All maps used commute with multiplication by $p$ between levels.
Embedding $R_r$ into $\mathbf Q_p/\mathbf Z_p$ by division by $p^r$,
the first two rows thus give increasing cyclic groups of orders
$p^{\min(r,b)}$ and $p^{\min(r,a)-\min(r,c)}$, respectively.
Their limits give the two extremal depths. The third row becomes
constant in order, but every element dies within $b$ transitions,
and a generator for $r\ge b$ requires all $b$.
\end{proof}

\begin{cor}[Independent realization]\label{finite:pair}
For fixed $V$, the ordered pairs $(B^1(M),B^2(M))$ for faithful
lattice actions are precisely all pairs of finite abelian $p$-groups
of exponent dividing $p^b$.
\end{cor}
\begin{proof}
The exponent bound was proved above and finiteness follows from
finite generation of the cochains in each degree over $\mathbf Z_p$
and torsion of the positive cohomology groups.
For each $1\le j\le b$ choose a quotient of $V$ retaining its
two largest cyclic factors and shortening the others until their
product has order $p^j$. Use the third or first row for this quotient
and inflate the lattice to $V$. At every level $B^1$ is unchanged.
Indeed a locally trivial cocycle vanishes on the kernel acting trivially
and so factors through the quotient. Every bicyclic subgroup downstairs
is the image of a bicyclic subgroup by lifting two generators.
The split formula and the transitions therefore give the same two
stable factors, respectively the kernel and target of passage to the limit.
Take direct sums and add one regular lattice to ensure faithfulness.
The latter contributes zero by freeness.
\end{proof}
\section{Exact restriction to arbitrary open subgroups}\label{sec:open-restriction}

Fix a finite extension $K/\Q_p$. Let $T$ be a free abelian pro-$p$
group of finite rank with a surjection onto a nontrivial finite abelian
$p$-group $V$ and kernel $T_0$. For $H\le V$ put
\[
 N_H=\sum_{h\in H}h,\qquad
 \I_H=\Z_p[H]/\Z_p N_H,\qquad
 q(H)=\frac{|H|}{\exp H},
\]
where $\exp 1=1$. Choose subgroups $H_1,\ldots,H_s\le V$ and a
permutation $\Z_p[V]$-lattice $P$, possibly zero. Assume the action on
\[
 L=P\oplus\bigoplus_{i=1}^s
       \Z_p[V]\otimes_{\Z_p[H_i]}\I_{H_i}
\]
is faithful. Put $G=L\rtimes T$, $A=L\times T_0$, and
$u_i=1\otimes\overline{1}$ in summand $i$. Write $[x]$ for the generic
$K_1$-class of a lattice element $x$, using additive notation both
for the lattice and for $K_1$. All $[u_i]$ lie in $J_K(G)$.
Indeed $N_{H_i}u_i=0$ implies $N_Vu_i=0$, so the determinant on the
right lattice cosets is one, and the representative is an integral unit.

\begin{thm}[Restriction formula]\label{thm:open-restriction}
Set $B_i=\langle [u_i]\rangle$ and $B=\sum_i B_i$. For an arbitrary
open subgroup $U\le G$, put
\[
 W=\im(U\longrightarrow V),\qquad
 t=[A:A\cap U],\qquad
 J_i=H_i\cap W,\qquad
 d_i(U)=\frac{q(J_i)}{\gcd(q(J_i),t)} .
\]
Then $B=\bigoplus_i B_i$ with $|B_i|=q(H_i)$. Restriction to $U$
has values in $J_K(U)$ on $B$, and
\[
 \ker(\res_U|_B)=\bigoplus_i d_i(U)B_i,\qquad
 \res_U(B)=\bigoplus_i\langle\res_U[u_i]\rangle,\qquad
 |\langle\res_U[u_i]\rangle|=d_i(U).
\]
The formula holds over every finite extension of $K$ with the same
generators. In particular it does not require a splitting of $U$ over
its image in $V$.
\end{thm}

We first prove a bound that controls passage to a smaller lattice.
For $W\le V$ let $G_W=L\rtimes T_W$, where $T_W$ is the preimage of
$W$ in $T$. Thus $G_W=AU$ for $W$ as in the theorem. Put $A'=A\cap U$.
The action of $W$ on $A'$ is faithful since $A'$ has finite index in
$A$. The fraction field of $\OO[[A']]$ embeds into $D_K(U)$, as
each nonzero denominator divides the nonzero central product of its
$W$-conjugates.

\begin{lem}[A bound inside the smaller lattice]\label{lem:open-depth}
Let $J\le W$, $y\in A$ and $N_J y=0$. Put $q(J)=p^m$ and
$[A:A']=p^d$. Then $p^{\max(m,d)}y$ lies in $A'$ and has zero
class in $K_1(D_K(U))$.
\end{lem}
\begin{proof}
For a cyclic subgroup $\langle g\rangle\le W$, every $z\in A'$ with
$N_{\langle g\rangle}z=0$ has zero class. In fact the corresponding
monomial $w$ in $M'=\Fr\OO[[A']]$ has cyclic norm one. For some
$h\in M'$ the element
\[
 f=\sum_{r=0}^{|g|-1}
      \left(\prod_{a=0}^{r-1}g^a(w)\right)^{-1}g^r(h)
\]
is nonzero by linear independence of distinct field automorphisms.
Shifting the index gives $g(f)=wf$, so $w$ is a commutator with
a lift of $g$ in $U$.

The finite $W$-module $A/A'$ has a filtration of length $d$ whose
factors have order $p$ and trivial action. Indeed, in any nonzero
successive quotient the subgroup killed by $p$ has a nonzero fixed
point by the orbit count for a $p$-group. Consequently any product
of $d$ elements of the ideal
$\mathfrak a=(p,g-1\mid g\in W)$ in $\Z_p[W]$ maps $A$ into $A'$.

Take $C\le J$ cyclic of order $\exp J$. Choose $g_1,\ldots,g_m$
in $J$ such that the products $g_1^{a_1}\cdots g_m^{a_m}$,
$0\le a_j<p$, represent $J/C$ once each. One can take lifts of
the generators along a chain with order-$p$ factors in $J/C$.
Write $S_j=\sum_{a=0}^{p-1}g_j^a$, $S=\prod_j S_j$, and
$b=p^{\max(0,d-m)}$. The identity
\[
 b S y-bp^m y
   =\sum_{j=1}^m b\, S_1\cdots S_{j-1}(S_j-p)p^{m-j}y
\]
holds also for $m=0$ with the empty product convention.
Since $S_j,S_j-p,p\in\mathfrak a$, both terms on the left and
each summand on the right lie in $A'$. The first term is killed
by $N_C$ since $N_C S=N_J$. Each term on the right is killed by
$N_{\langle g_j\rangle}$ since $S_j-p$ is a multiple of $g_j-1$
and $W$ is abelian. The cyclic calculation now gives $[bp^m y]=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:open-restriction}]
We use restriction of scalars on generic $K_1$. For clarity, the
coset description works for any open subgroup $U$. Let $A''$ be
the intersection of the $G$-conjugates of $A'$. Every nonzero
element of $\OO[[A]]$ divides its multiplication determinant over
$\OO[[A'']]$, which is nonzero by finite freeness and the domain
property. Taking the product of the $V$-conjugates of the determinant
then gives a common central denominator in $\OO[[A'']]$. Thus
inverting its nonzero $V$-invariants suffices for all the lattice
denominators in $G,G_W,U$. Each resulting algebra is finite
dimensional over the fraction field of the corresponding invariant
ring, so all regular elements are inverted. Localizing the integral
coset bases gives free right module bases in the generic algebras.
Restriction is therefore transitive and extension back is induced
by inclusion.

First restrict from $G$ to $G_W$. The diagonal coset matrix gives
$\res_{G_W}[u_i]=[y_i]$, where, choosing representatives separately
for each $i$, we can take
\[
 y_i=\sum_{v\in V/(WH_i)}\ \sum_{h\in H_i/J_i} vh u_i .
\]
Indeed the products $vh$ represent $V/W$ and inverse lifts can be
used as the right module basis. We have $N_{J_i}y_i=0$ by summing
over $H_i$. Lemma~\ref{lem:open-depth} with $A'=A$ proves that
$q(J_i)[y_i]=0$ in $K_1(D_K(G_W))$.

Suppose $\sum_l a_l[y_l]=0$ there, with $a_l\in\Z$. Fix $i$ with
$J_i\ne 1$ and restrict further to $G_{J_i}$. By transitivity the
resulting relation is represented by
\[
 z=\sum_l a_l\sum_{v\in V/J_i}v u_l,\qquad N_{J_i}z=0 .
\]
Choose the representatives first on the cosets in $H_i/J_i$ and
include the identity. In the copy $\I_{H_i}$ indexed by $H_i$ in
summand $i$, take the sum of coefficients on $J_i$ modulo $|J_i|$.
This is well defined since $N_{H_i}$ contributes $|J_i|$ there.
It is $J_i$-invariant. Set the map to zero on the other copies and
summands, and send $1$ of $\Z/|J_i|$ to a primitive $|J_i|$-th
root of unity. The resulting character $\eta$ satisfies
$\eta(z)=\zeta_{|J_i|}^{a_i}$. The action of $J_i$ on $L$ is faithful,
and $T_{J_i}$ is a free abelian pro-$p$ group mapping onto it.
Lemma~\ref{detect}, after a finite coefficient extension if needed,
implies $\eta(z)^{\exp J_i}=1$. Hence $q(J_i)\mid a_i$. For $J_i=1$
this divisibility is automatic. This proves the independence and exact
orders at $G_W$, including the assertion about $B$ by taking $W=V$.

It remains to pass from $G_W$ to $U$. If $W=1$ all $y_i$ already
vanish. Otherwise choose representatives in $A$ for the $t$ cosets
of $U$ in $G_W$. For $y\in A$ the matrix of multiplication by $y$
is monomial. The product of its nonzero entries in $A'$ is represented
additively by $ty$, since the representatives cancel under permutation
and $A$ is abelian. Its class is therefore $[ty]$ up to the sign of
that permutation. For odd $p$ every cycle has odd length. At $p=2$
choose an involution $g$ in $W$. There exists $h\in M'=\Fr\OO[[A']]$ with
$g(h)\ne h$, and $g(h-g(h))/(h-g(h))=-1$. Thus the sign is a
commutator already over $D_K(U)$, even if the lift of $g$ has
infinite order.

It follows that $\res_U[u_i]=[t y_i]$. This lies in $J_K(U)$ since
$t y_i\in A'$ is an integral unit and $N_W(t y_i)=0$, the latter
giving the reduced norm by the diagonal lattice coset matrix.
Lemma~\ref{lem:open-depth} with $J=J_i$ shows that $d_i(U)$ kills
this class, as $t d_i(U)=\operatorname{lcm}(t,q(J_i))$. Conversely
any relation with coefficients $a_i$ maps under inclusion into
$D_K(G_W)$ to $\sum_i t a_i[y_i]=0$. The preceding independence
gives $q(J_i)\mid t a_i$, or equivalently $d_i(U)\mid a_i$, for
every $i$. All arguments apply over each finite coefficient extension.
\end{proof}

\begin{cor}[Simultaneous kernel on the displayed classes]
\label{cor:proper-open}
Let $r$ be the number of cyclic factors of $V$ of order $\exp V$
in its elementary divisor decomposition. Then
\[
 \bigcap_{U<G\ {\rm open}}\ker(\res_U|_B)
 =
 \begin{cases}
 \displaystyle\bigoplus_{i:\ H_i=V} B_i[p],& r\ge 2,\\
 0,&r=1 .
 \end{cases}
\]
\end{cor}
\begin{proof}
It suffices to intersect over index-$p$ subgroups by transitivity,
since every proper open subgroup is contained in one by passage to
a finite $p$-group quotient. If $H_i<V$, choose an index-$p$ subgroup
$W$ containing it. Restriction to $G_W$ is injective on $B_i$.
For $H_i=V$ and $r=1$, take $W$ obtained by multiplying the unique
largest cyclic factor by $p$. Its exponent is $\exp(V)/p$, so
$q(W)=q(V)$ and the same injectivity holds. If $r\ge 2$, every
index-$p$ subgroup of $V$ has exponent $\exp V$. Indeed a linear
equation modulo $p$ on the two largest factors has a primitive
solution in its kernel. For $[G:U]=p$ we have $[V:W]t=p$, so either
$W=V$ and $t=p$ or $[V:W]=p$ and $t=1$. In both cases $d_i(U)=q(V)/p$
for $H_i=V$. The coordinatewise kernel formula proves the claim.
\end{proof}

\section{Finiteness for every faithful lattice}\label{all}
Keep $T$ and the unramified coefficients of Section~\ref{logsection}. Here $V$ can be any nontrivial finite abelian $p$-group, including a cyclic group, and $L$ can be any faithful $V$-lattice. Put
\[
 A_H=\operatorname{tors}(L_H),\qquad
 S_0=\bigoplus_{1\ne C\le V,\ C\ {\rm cyclic}} A_C .
\]
The subscript on $L$ means coinvariants. Define a finite quotient $S$ of $S_0$ by the following relations.
\begin{enumerate}
\item Identify $x\in A_C$ with $v x$ for $v\in V$.
\item For each $W\le V$ and $z\in Z^1(W,L)$ make the following function additive on $W$:
\[
 s_z(v)=\big(z(v)\bmod(v-1)L\big)_{\langle v\rangle},\qquad s_z(0)=0.
\]
\end{enumerate}
The value is torsion by the cyclic norm condition. The relations use only finitely many cohomology classes because coboundaries contribute zero and $H^1(W,L)$ is finitely generated and killed by $|W|$. The sum of the natural projections defines $\rho:S\to A_V$. Write $E_L=\im\rho$. This equals the sum of the images of the $A_C$ in $A_V$.

\begin{thm}[Finite bound from the lattice action]\label{finitebound}
Let $J_{\rm lat}$ be generated by the norm-zero lattice elements and let $J_{\rm Art}$ be the image of $\art_K(G)$. Put $E=0$ except when $p=2$ and $V$ is cyclic of order $2^a$, in which case put $E=(\Z/2)^{a-1}$. Then
\[
 J_K(G)/(J_{\rm lat}+J_{\rm Art})\ \text{is a subquotient of }(\ker\rho)\oplus E.
\]
In particular $J_K(G)$ is finite, with
\[
 |J_K(G)|\ \mid\
 |B^2(M)|\,|A_V/E_L|\,|\ker\rho|\,|E|.
\]
This bound uses only the $V$-lattice. It is uniform in the unramified coefficient field and the lattice $T$ surjecting onto $V$.
\end{thm}
\begin{proof}
Set $I=\ker(K_1(\Lambda)\to K_1(D))$. Let $Y=\logg(I)$, using the determinant definition of the integral logarithm (the scalar component is the logarithm of the augmentation determinant). In particular $\omega(Y)=0$. No closure of $Y$ is taken.

For $W\le V$ let $G_W=L\rtimes T_W$ with $T_W$ the inverse image of $W$. Its generic algebra embeds in $D$ by the common lattice denominators. The class measure pushforward from $G_W$ to $G$ commutes with the logarithm by the group-ring inclusion, as can also be checked at each finite quotient. Apply the proof of Lemma~\ref{twist} in $G_W$ and push to $\mathcal M/Y$. That proof requires no noncyclicity. The resulting symbol for $z,v$ is represented by
\[
 \lambda\big(\langle(z(v),t)\rangle-\langle(0,t)\rangle\big),
 \qquad \bar t=v,\quad\Tr(\lambda)=1.
\]
For a cyclic $C$ choose a generator $v$. Evaluation at $v$ identifies $H^1(C,L)$ with $A_C$ by the norm criterion, so this defines a homomorphism from $A_C$. It is independent of the generator: if $v'=kv$ is also a generator, evaluation of the same cocycle at $v'$ is $k$ times its old value in $L_C$, and the symbol is multiplied by $k$ as well. This applies to all $A_C$ since $k$ is invertible there. For any $W$ the symbol above is the one from $\langle v\rangle$ by the identical point-mass formula. Conjugating by $T$ and using additivity on $W$ now proves both sets of relations. We have constructed
\[
 \beta:S\longrightarrow\mathcal M/Y,\qquad \omega\beta=\rho .
\]

We explain the change needed in Lemma~\ref{power}. For each nonidentity $v$, put $C=\langle v\rangle$ and choose a finite set of representatives for $H^1(C,L)$. On the part of $\Ccl(G_C)$ above $v$ take all differences by the corresponding twists and push to $\Ccl(G)$. The twists need not act on $\Ccl(G)$. Nevertheless, any two classes above $v$ with the same terminal power up to $G$-conjugacy can be lifted to a pair related by one such twist on $\Ccl(G_C)$. Indeed first conjugate one representative in $G$ to make the powers equal. The $T$-coordinates coincide and the remaining difference is a cyclic norm-zero vector. Conjugation by $L$ adjusts it modulo $(v-1)L$. The converse follows by taking powers. Distinct $T$-coordinates cannot collide.

Consequently the test-function argument in Lemma~\ref{power} works with the finite sum of these pushed difference maps: a function annihilating their images is exactly one constant on power fibres. The images modulo $p$ are compact. The descending elimination thus writes the logarithm of an integral norm-one class as $(p-\Phi)B$ plus finitely many pushed differences. As before make their inputs augmentation zero by subtracting masses at $1$. Every pushed difference is a symbol by Lemma~\ref{twist} in its cyclic subgroup. Their sum belongs to $\beta(\ker\rho)$ modulo $Y$ since $\omega(p-\Phi)=0$. The mass equation and Lemma~\ref{expo} remove the first term modulo $Y$ when $V$ is noncyclic or $p$ odd. Indeed the odd-prime argument used no noncyclicity.

For the remaining dyadic cyclic case let $H=\{a'\in\OO:2a'\in\log(\OO^\times)\}$. Then $\OO/H\simeq\F_2$: after taking out the residue root, $\log(1+2x)/2\equiv x-x^2\bmod2$, whose image in the residue field has index two, and $\log(1+4\OO)=4\OO$. For each $j>0$ the elements of order $2^j$ are odd powers of a generator of the same cyclic subgroup. Its sign character works on that entire component. Thus the dyadic argument of Lemma~\ref{expo} removes $(2-\Phi)B_j$ whenever $\varepsilon B_j\in H$. The possible remaining terms modulo $Y$ are the image of a homomorphism from
\[
 \ker\big((\OO/H)^a\xrightarrow{\ \sum\ }\OO/H\big)\simeq E.
\]
Indeed lift each mass by a point mass at its order, apply $2-\Phi$ and reduce modulo $Y$. The resulting homomorphism is independent of all choices by the component argument. The mass equation ensures the tuple is in this kernel.

There is a well-defined homomorphism $J_K(G)\to\mathcal M/Y$ by taking integral lifts. Its kernel is exactly $J_{\rm lat}+J_{\rm Art}$: if the logarithm belongs to $Y$, correct by an element of $I$, then apply Lemma~\ref{loglemma} and the scalar and monomial calculation in the proof of Theorem~\ref{main}. For cyclic $V$ the determinant still forces $t=0$ first, so the permutation sign is then positive, and a nontrivial dyadic action still has an involution. Conversely both subgroups have logarithm zero. Finally $J_{\rm lat}$ is a quotient of $A_V/E_L$ by the cyclic field calculation of Section 2, while Theorem~\ref{artin} bounds the other subgroup. This proves the divisibility.
\end{proof}

For noncyclic $V$, when $L$ is a sum of inflated norm lattices and permutation lattices, every cyclic symbol comes from a global cocycle and the tensor calculation in Lemma~\ref{pairing} makes $\rho$ injective. In that family $J_{\rm Art}=0$. If the quotient exponents are smaller than $e$, this still proves generation by lattice elements, although the lower test need not give their exact orders. For the family of Theorem~\ref{main} the bound is attained.

\begin{cor}[Finite precision on a fixed tower]\label{precision}
In Theorem~\ref{finitebound} put
\[
 \mathcal U=\ker\big(K_1(\Lambda)\longrightarrow K_1(D)
                      \xrightarrow{\nr} Z(D)^\times\big).
\]
The map $\mathcal U\to J_K(G)$ to the discrete group is continuous for the profinite topology on integral $K_1$. There are a single finite quotient $D_0$ of $G$ and an integer $b\ge1$ such that equality modulo $p^b$ of all split irreducible determinant values through $D_0$ for two elements of $\mathcal U$ forces their generic images to agree modulo $J_{\rm Art}$. This subgroup is the smallest possible loss, even with all finite representations at full precision. In particular exact detection by finitely many Artin congruences is equivalent to the vanishing of $J_{\rm Art}$.
\end{cor}
\begin{proof}
Here continuity deserves proof: no topology on generic commutator quotients is implicit. The domain is compact by integral continuity and the lattice determinant test of Section 2, since finite determinant evaluations are continuous (use coefficient reduction). Write $I$ as in the proof above. For each class in $\mathcal U$ we can multiply by an element of a \emph{fixed compact subset} of $I$ to leave its logarithm in a fixed finite list. To check this strengthen the elimination as follows.

There are only finitely many pushed twist maps in the power-fibre step, one finite set for each $v$. The successive corrections for the same map may be combined. For each augmentation-zero input choose one of the finitely many representatives $\lambda(\langle(0,t)\rangle-\langle1\rangle)$ for the projection of $\omega$ to the acting cyclic group. As in Lemma~\ref{twist}, the difference of the two inputs can be further corrected on $A$ so its $\omega$ is zero. The resulting twist difference is realized using $\theta_z(u)u^{-1}$ with $u$ in the compact group of augmentation-one integral units of $G_C$. All these correcting classes lie in $I$ and form a compact family by continuity of the inclusion and twist. For the exceptional dyadic case retain also a fixed representative for each of the finitely many mass tuples in $E$ before making exponential corrections.

The proof of Lemma~\ref{expo} uses a bounded number of factors, since the sign graph and the chosen paths are finite. At odd primes the homogeneous inputs range over compact sets and exponentiation is continuous. At two the allowed pairs $(X,c)$, with the specified support, $c\in1+2\OO$ and $\log c=2\varepsilon X$, form compact sets. Their exponentials in that proof are continuous by uniform convergence on every finite quotient, using nilpotence of the residue augmentation ideal. Inverses and finite products preserve compactness. Thus the asserted compact subset exists. The logarithm is continuous by its finite-level formula.

On $\mathcal U$ the kernel of $\logg$ is finite by Lemma~\ref{loglemma}, the scalar and monomial calculation, and finiteness of $\art_K(G)$ and $A_V$. Thus only finitely many corrected classes occur. In particular $I$ is a finite union of translates of a compact subset of $I$: take exactly the corrected classes lying in $I$ and multiply by the inverse of the compact set. This proves closedness and hence continuity by finite index.

The common kernel of all finite determinant maps on $\mathcal U$ is $\art_K(G)$. The open preimage of $J_{\rm Art}$ contains it. Cover the compact complement by determinant tests distinguishing a value from one modulo some $p$-power. A finite subcover, a common quotient and the maximum precision suffice. Apply this to the ratio of the given classes. No tests can distinguish an element of $\art_K(G)$ from the identity. This proves optimality.
\end{proof}

For $H_i=V$ and unramified coefficients with noncyclic $V$, Theorem~\ref{main} makes $B$ the entire simultaneous kernel. In this case the formula describes restriction on all of $J_K(G)$.

\section{Cyclotomic realizations}\label{arithmetic}
For a central integral idempotent $f$ write $J(f)$ for the common kernel of the block $f\Lambda\to fD$. The decomposition by $f,1-f$ decomposes all three groups defining $J$, so $J(f)$ is a direct factor.

\begin{thm}[Exact kernels in towers]\label{arith}
Let $U_0=\bigoplus_{i=1}^s\Z/p^{m_i}$, with $s,m_i\ge1$, and fix $d=p^h\ge s+1$.
\begin{enumerate}
\item Over the degree-$d$ layer of the cyclotomic $\Z_p$-extension of $\Q(i)$ there is a Galois extension containing the cyclotomic direction, unramified outside $p$, with torsion-free group $G$ and $J_K(G)\simeq U_0$ for every finite unramified $K/\Q_p$.
\item At $p=2$ let $F^+$ be the degree-$d$ layer of the cyclotomic $\Z_2$-extension of $\Q$. There is a Galois extension of this totally real field containing its cyclotomic direction, unramified at finite places outside $\{2,7,29,113\}$, with group $\widehat G$ and an integral central idempotent $f$ such that
\[
 J_{\Q_2}(f)\simeq U_0 .
\]
The upper extension contains $i$ and the group has involutions. The assertion concerns one block. For $s=1$ the single base $\Q(\sqrt2)$ works for every exponent.
\end{enumerate}
\end{thm}

\begin{proof}
Theorem and Definition 0(iv)$\Rightarrow$(i) of \cite{GJ} gives freeness of rank two over $\Q(i)$ for the maximal pro-$p$ extension unramified outside $p$. Indeed an element satisfying the local $p$-power test at $p$ and valuation divisibilities elsewhere has a $p$th-power ideal, so by the Gaussian Euclidean algorithm only a unit remains. At odd $p$ all such units are $p$th powers and the unramified completions above $p$ contain no primitive $p$th roots. At two the remaining class $i$ is not a square in $\Q_2(i)$ since $\Phi_8(1+X)$ is Eisenstein. There is one place over two and the two root ranks are one, while at odd $p$ they are zero. There is one complex place and no real place. Over $\Q$ at two the same test holds since $-1$ is not a square in $\Q_2$ and the root ranks are one. Thus \cite[Theorem 2]{GJ}, allowing complexification of real places, gives the free pro-$2$ product $\Z_2*C_2$ for the maximal pro-$2$ extension of $\Q$ unramified at finite places away from two.

Choose a free infinite generator $\sigma$ with cyclotomic coordinate $1$, and the other generator $\tau$ with coordinate zero. In the free case this is an invertible generator change by swapping, powering by a unit and multiplying by a power of the other generator. In the free product $\tau$ generates $C_2$. It acts nontrivially on $i$: otherwise the character of $\Q(i)$ would factor through the cyclotomic $\Z_2$ direction, which is totally real. Multiplying $\sigma$ by $\tau$ if needed makes $\sigma$ fix $i$ without changing its coordinate.

Recall the quotient construction. Suppose a pro-$p$ target $B$ has generators $a_0,b_0,\ldots,b_{d-1}$ with coordinates $1,0,\ldots,0$ under $\nu:B\to\Z_p$. Use
\[
 \sigma\mapsto ((a_0,1,\ldots,1),\text{shift}),\qquad
 \tau\mapsto ((b_0,\ldots,b_{d-1}),1)
 \quad\text{in } B^d\rtimes C_d .
\]
In the free-product case take all $b_i$ involutions. The inverse image of $d\Z_p$ maps to the base of the wreath product. Projection to coordinate zero is onto because $\sigma^d$ maps to $a_0$ and the $d$ conjugates of $\tau$ yield all $b_i$ up to conjugation by powers of $a_0$. These elements generate the subgroup by rewriting words with representatives $\sigma^j$, $0\le j<d$, and taking closures. The new cyclotomic coordinate is the old one divided by $d$. For (1) use Corollary~\ref{prescribe}, with the first acting generator as $a_0$, first-coordinate projection for $\nu$, and the second acting generator and the $u_i$ in the remaining list padded by identities.

For (2) take $a=\max m_i$, $V=C_{2^a}^2$ and $T=\Z_2^2$ as before but use the quotients
\[
 Q_i=V/\langle 2^{m_i}(1,-1)\rangle.
\]
They have orders $2^{a+m_i}$ and common exponent $2^a$ by a basis change. With $L=\bigoplus_i\I_{Q_i}$ inflated, put $G=L\rtimes T$. Swapping the acting generators preserves every kernel, so an involution $c$ acts on $G$ by this swap and by the negative of the induced basis permutation on each norm lattice. In $B=G\rtimes\langle c\rangle$ take the first acting generator as $a_0$ and $c,u_1c,\ldots,u_sc$ as involutions padded by $c$. Together with $a_0$ they generate. Use the sum of the acting coordinates as $\nu$. The sign $B\to\langle c\rangle$ agrees on the displayed subgroup generators with the character of $F^+(i)/F^+$. Hence the extension contains $F^+(i)$ with subgroup $G$ above it.

We produce a fixed odd-order auxiliary kernel. Put $E=\Q(\zeta_{28})$, $\Delta=\Gal(E/\Q)=C_6\times C_2$. Write $\kappa$ for the mod-seven cyclotomic character and $\epsilon$ for the sign on $i$. For $x=2-\zeta_{28}$ one has
$\operatorname{Norm}_{E/\Q}x=\Phi_{28}(2)=3277=29\cdot113$.
The order of $2$ modulo $29$ is $28$, so under the embedding into $\Q_{29}$ given by lifting this primitive root, $x$ has valuation one and all other conjugates are units. Define
\[
 \alpha=\prod_{g\in\Delta}g(x)^{a_g},\qquad
 1\le a_g\le 6,\quad a_g\equiv(\kappa\epsilon)(g)^{-1}\pmod7 .
\]
The valuation excludes a seventh power. Reindexing gives $h(\alpha)\equiv\alpha^{(\kappa\epsilon)(h)}\bmod E^{\times7}$. As $\mu_7\subset E$, adjoining a seventh root gives a normal extension of $\Q$ with kernel $C_7$ over $E$ and conjugation action $\kappa/(\kappa\epsilon)=\epsilon$ by the root pairing. Indeed automorphisms over $E$ multiply the root by seventh roots of unity, and the nontrivial subgroup is all of $C_7$. The preimage of $\ker\epsilon=C_6$ is abelian by centrality of its kernel and cyclicity of its quotient. Its unique subgroup of order six is normal in the whole group. The quotient is dihedral of order fourteen with quadratic field $\Q(i)$ (a lift of the nontrivial involution has square in $C_7$ fixed by inversion). The polynomial discriminants give the ramification bound.

The dihedral extension remains dihedral over $F^+$ since its only possible common nontrivial $2$-extension is imaginary. Its intersection with the pro-$2$ tower over $F^+$ is exactly $F^+(i)$. The compositum therefore has group
\[
 \widehat G=(C_7\times G)\rtimes\langle c\rangle,\qquad c\text{ inverts }C_7 .
\]
In $\Z_2[C_7]$ the nontrivial characters have two Frobenius orbits of length three, interchanged by inversion since $-1\notin\langle 2\rangle\bmod7$. Indeed the two cubic factors of the seventh cyclotomic polynomial modulo two are separable and lift uniquely. Take $f$ to be the sum of their idempotents. The two corners are exchanged by $c$. For either idempotent $f_1$ the diagonal corner is $\OO'[[G]]$ with $\OO'=\Z_2[\zeta_7]$, since the $c$-coset contributes zero to that corner. The two idempotents and their translates by $c$ supply matrix units. Therefore
\[
 f\Z_2[[\widehat G]]\simeq M_2(\OO'[[G]]),\qquad
 fD_{\Q_2}(\widehat G)\simeq M_2(D_{\Q_2(\zeta_7)}(G)).
\]
The second assertion follows by clearing lattice denominators over $A$ by their coefficient and conjugate products. The common central localization is semisimple by the lattice crossed product in characteristic zero (average an $M_A$-linear projection over coset lifts). Matrix stabilization identifies the integral images and preserves reduced norm, as seen after splitting on a single diagonal corner. The field is unramified of degree three. Theorem~\ref{main} gives (2).
\end{proof}

\section{Scope and provenance}
The main upper bound is the elimination in Sections~\ref{logsection}--\ref{conclude}. It requires neither a comparison of the entire Whitehead group with an associated graded algebra nor passage to a closure of generic commutators. The initial terms are used for the lower bound and the finite test. Theorem II.1.1 of \cite{E} concerns open centre and II.2.1 assumes a finite or very small derived group. The nontrivial norm-lattice examples here have infinite moving lattice, and the action has $p$-power order. The finite-by-abelian examples of \cite[Theorems 1.1--1.2 and Proposition 8.2]{WC} have a different relative boundary. The arithmetic statements of \cite[Theorems 1.1--1.2]{OA} about absolute orientations are comparison points only. No existence statement for zeta classes on the present towers is used or proved.

The ramified case of exhaustion remains open here. Extra roots can already give scalar classes in \cite{W}. The induced mixed-order case in Section~\ref{sec:open-restriction} only computes the indicated subgroup unless exhaustion has been proved separately. Theorem~\ref{artin} applies also to those induced examples. Even a nonzero integral Artin kernel in Section~\ref{finite} gives no counterexample in generic $K_1$ without controlling localization. A totally real base in Theorem~\ref{arith}(2) does not give a totally real tower. The pure semidirect groups of Corollary~\ref{prescribe} would require at least two independent $\Z_p$-directions already over the base.

AI tools used: ChatGPT
\end{document}